\documentclass[11pt,oneside]{amsart}
\usepackage[a4paper,top=25mm,bottom=25mm,left=29mm,right=29mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Counting Williams numbers for almost all weights},pdfauthor={Daniele Cappello},pdfsubject={Research preprint 0.11}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\G}{\mathrm{GRH}_{\mathrm D}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\code}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\title[Williams numbers for almost all weights]{Counting Williams numbers\\ for almost all weights}
\author{Daniele Cappello}
\dedicatory{With UNICO/NOUS, the research framework designed and directed by the author}
\date{Preprint 0.11 \quad 22 December 2026}
\begin{document}
\begin{abstract}
Let $0<\tau<1$ be fixed. Assuming the generalized Riemann hypothesis
for Dirichlet $L$-functions, we give a counting argument for almost every
weight $a$ up to $(\tau\log X/\log\log X)^{1/\tau}$.
For each such weight we obtain $X^{1-\tau+o(1)}$ squarefree composite
integers $n\le X$ with about $\tau\log X/\log\log X$ distinct prime
factors, all greater than $a$, satisfying $p^2-a^2\mid n-p$ at every
prime factor $p$. One can choose disjoint families for distinct weights.
The exponent is sharp under the stated restriction on the number of
factors. The argument does not prescribe a single fixed weight.
\end{abstract}
\maketitle

\section{The counting problem}

For a positive integer $a$, a squarefree composite $n$ is an $a$-Williams
number if $n\ne a$ and for every prime $p\mid n$ both
\[
             p-a\mid n-a,\qquad p+a\mid n+a
\]
hold \cite{Echi,BEP}. We ask how many such $n$ one can produce below
a common bound when $a$ varies. We impose the stronger condition
\begin{equation}\label{full}
           p>a,\qquad p^2-a^2\mid n-p\qquad (p\mid n,\ p\text{ prime}).
\end{equation}
Reducing modulo the two factors gives the required signs. For odd
$p>a$ and odd $a$ the two signs alone give divisibility by
$(p^2-a^2)/2$, since $(p-a,p+a)=2$.

We write $\omega(n)$ for the number of distinct prime factors, $P^+(m)$
for the largest prime divisor of $m>1$, and $P^+(1)=1$. All logarithms
are natural. The assumption $\G$ places every zero of every Dirichlet
$L$-function in the open critical strip on its middle line.
We use $\G$ for the auxiliary prime and character bounds in Sections 3
and 4. The smooth-shift estimate in Section 2 does not use it.
Section~\ref{scope} states exactly what is formalized.
\clearpage
\begin{theorem}\label{main}
Assume $\G$. Fix $0<\tau<1$. For every sufficiently large integer $X$ put
\[
  Y=\left\lfloor\left(\frac{\tau\log X}{\log\log X}\right)^{1/\tau}
       \right\rfloor,\quad
  \mu=Y^\tau,\quad \delta=1/\log Y,\quad k=\fl{(1-\delta)\mu}.
\]
There are a set $A_X\subseteq\{1,\ldots,Y\}$ of size $Y-o(Y)$ and
pairwise disjoint sets $\mathcal V_a$ for $a\in A_X$, each containing
at least $X^{1-\tau-o(1)}$ squarefree composite integers $n$ satisfying
\eqref{full} and
\[
 X^{1-o(1)}\le n\le X,\quad (n,a)=1,\quad
 \omega(n)\text{ odd},\quad |\omega(n)-1-\mu|\le\delta\mu .
\]
All prime factors of $n$ are in $(2Y,3Y]$ except one prime greater
than $3Y$ common to the family for $a$. The error terms are uniform in
$a\in A_X$. Conversely, even without \eqref{full}, there are at most
$X^{1-\tau+o(1)}$ positive integers up to $X$ with $\omega(n)\ge k$.
\end{theorem}

For $0<\varepsilon<1$ we may take $\tau=\varepsilon/2$ and obtain
at least $X^{1-\varepsilon}$ witnesses for each nonexceptional weight.
The range of weights then depends on $\varepsilon$. There is no estimate
uniform as $\tau$ tends to zero.

\begin{corollary}\label{density}
Assume $\G$. Put $\eta=247/250$. For all but $o(Y)$ positive integers
$a\le Y$ there are more than $2^{\fl{a^\eta}}$ distinct $a$-Williams
numbers satisfying \eqref{full} with an odd number of at least $a^\eta$
prime factors. In particular the set of such weights has natural density
one.
\end{corollary}

\noindent The proof, given below before the final choice of $X$, takes
$\tau>\eta$. This is a different regime from $\tau$ near zero.

\subsection*{Related results}
Echi \cite{Echi} gives a family of weights $3p$. The restriction proposed
in \cite[Conjecture 2.7(2)]{BEP} is inconsistent with
Corollary~\ref{density} under $\G$; no conclusion about part (1) is
needed. The weight-one result reported by Shunia \cite[Theorem 1.1]{Sh}
would itself contradict the restriction. His count keeps $a=1$ fixed.
The conclusions are logically distinct: a result for a single weight
does not estimate the proportion of admissible weights, and our
exceptional sets may always contain the weight one. We adapt his
character pruning and auxiliary-prime ideas \cite[Sections 4, 11]{Sh},
not his existence theorem. A second coordinate keeps track of parity. Our use of smooth
shifts is an application of existing uniformity and linear-forms
estimates. We make no priority claim for the supply lemma or for
excluding the proposed restriction. An earlier unpublished version
of this project obtained positive lower density. Here the proportion
tends to one and we control the count at a common height.
\clearpage

\section{Smooth shifts for nearly every weight}

Fix $0<\theta<\min(\tau,1/2)$ and let $Y$ for now be any sufficiently
large integer. Set $I=(2Y,3Y]$, $y=(6Y)^\theta$ and
$s(t)=\one_{1\le t\le6Y,\ P^+(t)\le y}$, interpreted as zero outside
the indicated interval. Write $\rho_*=\rho(1/\theta)>0$, where
$\rho$ is the Dickman function. Here $p$ always denotes a prime.
\begin{lemma}\label{supply}
For fixed $\theta$ we have
\begin{equation}\label{Lone}
 \sum_{a=1}^Y\left|\sum_{p\in I}(\log p)s(p-a)s(p+a)-\rho_*^2Y\right|
       =o_\theta(Y^2).
\end{equation}
\end{lemma}

\begin{proof}
For $w\ge2$ fixed put $W=\prod_{p<w}p$ and
$\Lambda_w(t)=W\one_{(t,W)=1}/\varphi(W)$. Write
\[
 C(a)=\sum_{m\in I\cap\Z}\Lambda(m)s(m-a)s(m+a),\qquad
 C_w(a)=\sum_{m\in I\cap\Z}\Lambda_w(m)s(m-a)s(m+a),
\]
where $\Lambda$ is the von Mangoldt function. The proper prime powers
in $C(a)$ contribute $O(\sqrt Y\log^2 Y)$ uniformly, by summing
trivially over their exponents.

\smallskip\noindent\textit{Removing the von Mangoldt weight.}
By \cite[Definition 1.1 and Theorem 1.4]{TT}, for some absolute $c>0$,
\[
 \|\Lambda-\Lambda_w\|_{U^3[N]}
 \ll (\log\log N)^{-c}+w^{-c}
\]
for each fixed $w$ once $N$ is large enough. The constant here is
independent of $w$. The qualitative estimate in \cite[(1.5)]{TT} also
suffices. We need the estimate on $I$, not just an initial interval.

Choose a prime $12Y<q<24Y$. Write $F=(\Lambda-\Lambda_w)\one_I$ on
$\Z/q\Z$ by zero extension, and use normalized averages on this group.
For $N\le3Y$ a cube with all vertices in $[1,N]$ modulo $q$ lifts
uniquely to an integer cube with these vertices: on each face the
difference between the two diagonal sums has absolute value below
$2N<q$ and is zero modulo $q$. The base point and the three adjacent
vertices determine the lift. The number of such cubes is at most $N^4$.
Consequently the group norm of a zero extension is at most the normalized
interval norm of \cite{TT}. Subtracting the truncations at $3Y$ and $2Y$
and using the triangle inequality gives
\[
                \|F\|_{U^3(\Z/q\Z)}\ll(\log\log Y)^{-c}+w^{-c}.
\]
\clearpage
Let $h(a)$ be the sign of $C(a)-C_w(a)$ on $[1,Y]$, zero elsewhere.
Extend $s$ by zero in the same group. Then
\[
  \sum_{a=1}^Y |C(a)-C_w(a)|=q^2\E_{m,a}F(m)h(a)s(m-a)s(m+a).
\]
There is no wraparound on the support. The absolute value of this
average is at most $\|F\|_{U^3}$. Indeed apply Cauchy--Schwarz in the
directions $(1,0),(1,1),(1,-1)$ successively. These directions leave
$a,m-a,m+a$ invariant, respectively, and each changes $m$ by the
translation parameter. At each step average over a translation along
the indicated line, remove the invariant factors bounded by one,
and square. Expanding the square and changing variables to the
difference of the two translations gives each remaining function
times its conjugate translate. After three steps the only remaining
average is the eight-vertex cube of $F$. No pointwise bound on $F$
is used. Thus
\begin{equation}\label{err}
 Y^{-2}\sum_{a=1}^Y|C(a)-C_w(a)|\ll(\log\log Y)^{-c}+w^{-c}.
\end{equation}

\smallskip\noindent\textit{Two moments at fixed $w$.}
We apply \cite[Theorem 1.1]{Lachand} with $N=6Y$, $u=1/\theta$,
$u_0=\lceil 1/\theta\rceil$ and coefficients bounded in terms of $W$.
For each reduced residue $r$ modulo $W$, put $m=Wb+r$ and take
$2Y<Wb+r\le3Y$, $1\le a\le Y$. The two forms $Wb+r\pm a$ have
nonproportional linear parts, and the box has volume $Y^2/W+O_W(Y)$.
For the second moment take a second residue $r'$ and variable $b'$.
The four linear parts
\[
        (W,0,\pm1),\qquad (0,W,\pm1)
\]
are pairwise nonproportional even for $r=r'$. The volume is
$Y^3/W^2+O_W(Y^2)$. In both cases the boxes are in $[-N,N]^j$ and
all forms are in $[1,4Y]$ there. Changing boundary conventions costs
$O_W(Y^{j-1})$ in dimension $j$; the diagonal $m=m'$ costs $O_W(Y^2)$
in the second moment. On summing over the reduced residues, the weights
cancel the density factors. We obtain
\begin{align*}
 \sum_{a=1}^Y C_w(a)&=\rho_*^2Y^2+o_{\theta,w}(Y^2),\\
 \sum_{a=1}^Y C_w(a)^2&=\rho_*^4Y^3+o_{\theta,w}(Y^3).
\end{align*}
It follows that $\sum_a(C_w(a)-\rho_*^2Y)^2=o_{\theta,w}(Y^3)$.
By Cauchy--Schwarz the total absolute error is $o_{\theta,w}(Y^2)$.
In \eqref{err} take the limit superior first in $Y$ for fixed $w$,
then let $w$ tend to infinity. This proves \eqref{Lone}.
\end{proof}
\clearpage
\subsection*{A route through two one-variable estimates}

We explain separately the route implemented in the formal companion.
It gives the lower bound needed below, without using second moments
in the shift. Write $I=(2Y,3Y]$, $J=(Y,4Y]$, $z=(6Y)^\theta$,
$s(n)={\bf1}_{P^+(n)\le z}$ for $n>0$, and $r=\rho(1/\theta)>0$.
Here $0<\theta<1/2$ is fixed. With $W=\prod_{p<w}p$ write
$B_w(n)=W{\bf1}_{(n,W)=1}/\varphi(W)$.

\paragraph{The two analytic inputs.}
On $G=\mathbb Z/q\mathbb Z$ use normalized averages; functions
supported in the displayed integer intervals are extended by zero.
For either input take $q=12Y+1$ (no primality is needed).
The first input is that for every $t>0$ one may fix $w$ such that
for all large $Y$,
\[
  \|{\bf1}_I(\Lambda-B_w)\|_{U^3(G)}\le t .
\]
This follows from Tao and Ter\"av\"ainen \cite[Definition 1.1 and
Theorem 1.4]{TT}. Indeed the norm on the band is at most the sum
of the norms for the initial intervals ending at $3Y$ and $2Y$.
For either interval, each modular cube in it lifts to a unique
integer cube. Opposite diagonal sums on each face are congruent
and their difference is smaller in absolute value than $q$, so all
the face equations hold over the integers. Conversely an integer
cube in the interval gives the modular cube and is determined by
its origin and three neighbours. The number of such cubes in
$[1,N]$ is at most $N^4$, so interval normalization bounds group
normalization. First choose $w$ large enough, then $Y$; the cutoff
uses $p<w$, not $p\le w$.

The second input is
\[
  \|{\bf1}_J(s-r)\|_{U^3(G)}=o_\theta(1).
\]
Here is a deduction from Lachand \cite[Theorem 1.1]{Lachand}
which does not assume a rate of decay.
Let $\Omega=\{0,1\}^3$, $L_e=x+e_1h_1+e_2h_2+e_3h_3$ and
$K=\{(x,h):Y+1\le L_e\le4Y\text{ for every }e\in\Omega\}$.
The same face argument applies to $J$. Thus the eighth power
of the norm times $q^4$ is
\[
 \sum_{S\subseteq\Omega}(-r)^{8-|S|}
 \sum_{(x,h)\in K\cap\mathbb Z^4}\prod_{e\in S}s(L_e).
\]
For $S\ne\varnothing$ apply the cited theorem with $N=6Y$ and
all parameters $u=1/\theta$. The body is convex, lies in
$[-N,N]^4$ since $|h_i|\le3Y$, and the linear parts $(1,e)$
are pairwise nonproportional. Crucially, the body retains the
constraints from \emph{all eight} vertices even when $S$ is smaller.
The inner sum is $\mathrm{vol}(K)r^{|S|}+o_\theta(Y^4)$.
For $S=\varnothing$ the lattice count differs from the volume by
$O(Y^3)$: only unit cells meeting one of the sixteen bounding
hyperplanes can contribute, and each slab of bounded thickness
meets $O(Y^3)$ such cells in the bounding box. Thus we may also use $\#(K\cap\mathbb Z^4)$
in place of volume for every subset, as in the formal statement.
The main terms sum to
$\mathrm{vol}(K)(r-r)^8=0$. Division by $q^4$ gives the claim.
The analytic estimates cited here are not imported as Lean theorems.

\clearpage
\subsection*{From these inputs to a supply}
Let $A(a)=\sum_{p\in I}(\log p)s(p-a)s(p+a)$ and
$C_w(a)=\sum_{m\in I}B_w(m)s(m-a)s(m+a)$, with $p$ prime.
The first uniformity input and the three Cauchy--Schwarz steps of
Lemma~\ref{supply}, including the prime power error, give
$\sum_{a=1}^Y |A(a)-C_w(a)|\le \delta Y^2$
for any fixed $\delta>0$ with an appropriate fixed $w$ and all
sufficiently large $Y$. Equivalently for this estimate, split the
weight as the difference of the truncations at $3Y$ and $2Y$
on the group. Apply the mean absolute error bound to each before
adding errors. The difference is taken on the group, so only
the final band requires the no-wrap assertion for the shifts.

For the second comparison let $B,h,g$ be bounded in absolute value
by one on $G$. Then
\[
  \left|\mathbb E_{m,a} B(m)h(a)g(m-a)f(m+a)\right|
  \le \|f\|_{U^3(G)} .
\]
Indeed put $x=m+a$, $v=m$. The factors other than $f(x)$
now depend on $v$, $x-v$ and $2v-x$ respectively. Apply
Cauchy--Schwarz in the directions $(1,0),(1,1),(2,1)$,
eliminating the invariant factors successively. The increments
of $x$ are $t,u,2v'$; doubling is a bijection on the odd group.
For real $f$ the remaining eighth moment is precisely the cube average.

Apply this inequality twice, replacing one copy of $s$ at a time
by $r$ on $J$, leaving it unchanged outside $J$. For the other
orientation change $a$ to $-a$. The sign of each discrepancy on
$1\le a\le Y$ and zero elsewhere serves as $h$, and
$B={\bf1}_I B_w/(W/\varphi(W))$. Both $m\pm a$ lie in $J$ on
this support. Thus with $D=r^2\sum_{m\in I} B_w(m)$ we get
\[
 \sum_{a=1}^Y |C_w(a)-D|
 \le 2q^2\,\frac{W}{\varphi(W)}\|{\bf1}_J(s-r)\|_{U^3(G)}
 \le \delta Y^2
\]
for large $Y$ at this fixed $w$. Each period has mass $W$,
so $D\ge r^2 Y/2$ once $Y\ge4W$. If a shift has fewer than
$r^2Y/(4\log(3Y))$ good primes then $A(a)<r^2Y/4$, costing
at least $r^2Y/4$ in the total discrepancy. With
$\delta=\varepsilon r^2/8$ at most $\varepsilon Y$ shifts fail.
This alternative route loses a harmless constant in the supply
threshold, not in the final exponent.

\clearpage
\section{A compatible family and its largest prime}
By Lemma~\ref{supply}, for all but $o(Y)$ weights $1\le a\le Y$,
at least $\rho_*^2Y/(4\log(3Y))$ primes $p\in I$ have both shifts
$y$-smooth. Call these weights admissible at scale $Y$. Constants
below may depend on $\theta,\tau$, but not on an admissible weight.

\begin{lemma}\label{crt}
Assume $\G$. For each admissible weight we can choose a prime
$p_0=p_0(a)>3Y$ and $N=Y^{1-o(1)}$ primes $p\in I$ such that, with
$M=p_0^2-a^2$,
\begin{equation}\label{pool}
 \log M\ll_\theta Y^\theta\log Y,\quad (p,M)=1,\quad
      p^2-a^2\mid M,\qquad p_0\equiv p\pmod{p^2-a^2}.
\end{equation}
The primes $p_0(a)$ may be taken distinct for all admissible weights.
\end{lemma}

\begin{proof}
Put $B_p=p^2-a^2$. If $a$ is even, $B_p$ is odd. If $a$ is odd,
partition the list by $e=v_2(B_p)$ and by the class of $p$ modulo
$2^e$. There are $O(\log Y)$ classes in total, since $3\le e\le
\log_2(9Y^2)$ and $p/a$ is one of at most four roots of $z^2=1$
modulo $2^e$. The latter follows since exactly one of $z-1,z+1$ has
valuation one for odd $z$. Keep a largest class. Fixing the residue
at this full power of two is needed for \eqref{full}.

An odd prime dividing $B_p$ divides exactly one of $p-a,p+a$, since
$(p-a,p+a)\mid 2(p,a)=2$. Give each odd prime up to $y$ an independent
fair sign. Retain $p$ if all odd primes dividing its two shifts have
the corresponding signs. The survival probability is at least
$2^{-\omega(B_p)}=Y^{-o(1)}$ uniformly: $\omega(B_p)!\le B_p\le9Y^2$.
A choice realizing at least the expectation leaves $Y^{1-o(1)}$ primes.
The coloring is performed separately for each weight.

Set $L=\lcm_p B_p$. For each maximal odd prime power in $L$, prescribe
$a$ on the $p-a$ side and $-a$ on the $p+a$ side. At 2 take the common
residue if needed. The Chinese remainder theorem yields $g$ such that
\[
  g\equiv p\pmod{B_p}\quad\text{for every retained }p,\qquad
  (g,L)=1,\qquad g^2\equiv a^2\pmod L.
\]
Indeed each prime power occurs in some $B_p$ and $p\nmid B_p$.
Since every prime base is at most $y$ and every power at most $9Y^2$,
we have $\log L\le y\log(9Y^2)$.
\clearpage

For clarity we record the analytic input used here and below. Under
$\G$, for any nonprincipal character $\chi\bmod m$, including imprimitive
ones, and $z\ge 3$,
\begin{equation}\label{chi}
 \left|\sum_{p\le z}(\log p)\chi(p)\right|
       \ll \sqrt z\,\log z\log(mz).
\end{equation}
This is \cite[Theorem 13.7, (13.20)]{MV}, deduced there from
(13.19) by removing prime powers. For a character induced from a
smaller modulus, the omitted primes in the prime sum divide $m$,
so their total weight is at most $\log m$.

Put $Z=(6YL)^6$. On $(Z,2Z]$ character inversion in the class $g$
modulo $L$ gives a main term $(1+o(1))Z/\varphi(L)$ by the ordinary
prime number theorem, since all the primes exceed $L$. By \eqref{chi}
the error is $O(\sqrt Z\log^2 Z)=o(Z/L)$ uniformly. Thus the number of
candidate primes is $\gg Z/(L\log Z)>Y$ for large $Y$. Greedily assign
a different $p_0$ to each of at most $Y$ weights. Then $L\mid M$,
$\log M\ll\log(2YL)$ and $p_0>3Y$. Discard the $O(\log M)$ primes
of the list which divide $M$. The remaining primes satisfy \eqref{pool}.
\end{proof}

\section{Selection with a parity coordinate}
Fix the weight, the prime $p_0$ and the remaining list $\mathcal P$
of Lemma~\ref{crt}. Work in
\[
  \mathcal G=(\Z/M\Z)^\times\times\Z/2\Z,\qquad
  b_p=(p\bmod M,1).
\]
The second coordinate is additive. We seek the identity $(1,0)$,
not an arbitrary target of $\mathcal G$. Write $\|t\|$ for distance
to the nearest integer. For $T\subseteq\mathcal P$ let
$D_T=\langle b_p:p\in T\rangle$ and $r=1/(100\log Y)$. Write
\[
 \psi(b_p)=e^{2\pi i t_{\psi,p}},\quad
 d_T(\psi)=|T|^{-1}\sum_{p\in T}\|t_{\psi,p}\|,\quad
 U_T=\{\psi\in\widehat D_T:d_T(\psi)\le r\}.
\]

\begin{lemma}\label{prune}
Assume $\G$. There exists $T\subseteq\mathcal P$ with $H=|T|\ge N/2$
such that every nontrivial character of $D_T$ satisfies
$d_T(\psi)>\gamma$, where $\gamma=Y^{-o(1)}$ is uniform in the weight.
\end{lemma}
\clearpage

\begin{proof}
We modify \cite[Proposition 4.1]{Sh}. For any $|T|\ge N/2$, take
as a list $\mathcal C$ either all characters of $\mathcal G$ trivial
on $D_T$, or one extension to $\mathcal G$ of each element of $U_T$.
Such extensions exist: on adjoining a generator whose coset has order
$h$, take an $h$th root of the prescribed value on its $h$th power.
If $j=|\mathcal C|$, summing the real parts on $T$ gives at least
$j|T|(1-2\pi r)$. By Cauchy--Schwarz,
\begin{align*}
 |T|j^2(1-2\pi r)^2
 &\le \sum_{p\in I}\frac{\log p}{\log(2Y)}
      \left|\sum_{\psi\in\mathcal C}\chi_\psi(p)\zeta_\psi\right|^2\\
 &\ll 2jY + j^2\sqrt Y\,\log(MY),
\end{align*}
where $\chi_\psi$ is the external character modulo $M$, extended by
zero on nonunits, and $\zeta_\psi\in\{1,-1\}$. Indeed for each row
there are at most two terms with the same external character; these
cost $O(Y/\log Y)$ each by the prime number theorem. We use only
$O(Y)$. All other terms use \eqref{chi}. It would not
be correct to treat a pure parity character as a nonprincipal
Dirichlet character. Since $\theta<1/2$, the second term is
$o(Nj^2)$. Consequently, for a sufficiently large absolute $C$,
\[
 [\mathcal G:D_T],\ |U_T|\le K:=\lceil CY/N\rceil=Y^{o(1)}.
\]

Start with $T=\mathcal P$. If $U_T$ contains a nontrivial subgroup,
remove the primes on which some member of that subgroup is not one.
For any removed prime the evaluations are uniformly distributed
over the roots of unity of some order $h\ge2$. The mean distance in
turns is $\lfloor h^2/4\rfloor/h^2\ge2/9$. Averaging over the subgroup
bounds the proportion removed by $5r$. The generated group lies in
a proper subgroup of the preceding group, so its index in $\mathcal G$
at least doubles. Since $5r(\lfloor\log_2 K\rfloor+1)=o(1)$, that many
steps would leave at least half the primes but violate the index bound.
At termination take $\gamma=r/K$. If $d_T(\psi)\le\gamma$, then
$\psi^j\in U_T$ for $0\le j\le K$ by subadditivity. A repetition puts
the entire cyclic subgroup in $U_T$; without a repetition we contradict
the size bound. Thus $\psi$ is trivial.
\end{proof}

\section{Sparse sampling and distinct products}
Choose each prime of $T$ independently with probability
$\lambda=\mu/H$, where $\mu=Y^\tau$. Since $H=Y^{1-o(1)}$, we have
$\lambda=o(1)$. Write $D=D_T$, and let $Z$ be the product of the
selected labels. For $z=e^{2\pi i t}$,
\[
 |1-\lambda+\lambda z|^2
  =1-\lambda(1-\lambda)|1-z|^2,\qquad
 |1-z|\ge4\|t\|.
\]
For a nonidentity character the proximity bound of
Lemma~\ref{prune} and Cauchy--Schwarz give
\begin{equation}\label{four}
 |\E\psi(Z)|
 \le\exp\left(-8\lambda(1-\lambda)\sum_{p\in T}\|t_{\psi,p}\|^2\right)
 \le\exp(-8(1-\lambda)\mu\gamma^2).
\end{equation}
\clearpage
As $\mu\gamma^2=Y^{\tau-o(1)}$ dominates $\log(2M)$ by \eqref{pool},
the sum of the upper bounds in \eqref{four} is $o(1)$. Character
orthogonality on $D$ yields
\[
 \Pr(Z=(1,0))=\frac1{|D|}\sum_{\psi\in\widehat D}\E\psi(Z)
      \ge \frac1{2|D|}\ge\frac1{4M}.
\]
There is no assertion that $D$ is the entire ambient group.

Let $S$ be the set of primes selected. The binomial tail bound gives
\[
 \Pr\bigl(\big||S|-\mu\big|>\delta\mu\bigr)
 \le 2\exp(-\delta^2\mu/3)=o(1/M).
\]
Indeed $\E e^{t|S|}\le \exp(\mu(e^t-1))$; applying Markov with
$t=\log(1+\delta)$ and $t=\log(1-\delta)$ gives the two tails by
$(1+u)\log(1+u)-u\ge u^2/3$ for $|u|\le1/2$. Here
$\delta=1/\log Y$. Subtracting the tail leaves probability at least
$1/(8M)$ of a successful selection in the desired window. No conditional
independence is used.

Each individual selection in this window has probability at most
$\lambda^{(1-\delta)\mu}$. Accordingly the logarithm of the number of
successful choices is at least
\begin{equation}\label{entropy}
 (1-\delta)\mu\log(H/\mu)-\log(8M)
       \ge (1-\tau-o(1))\mu\log Y .
\end{equation}
For each such choice set $m=\prod_{p\in S}p$ and $n=p_0m$.
By construction $m\equiv1\bmod M$ and $|S|$ is even and positive.
For $p\in S$, \eqref{pool} implies
\[
       n\equiv p_0\equiv p\pmod{p^2-a^2}.
\]
The remaining factor $p_0$ satisfies the condition since
$M=p_0^2-a^2$ divides $n-p_0$. All factors are distinct and larger
than $a$, so $n$ is squarefree, composite and coprime to $a$.
The number of prime factors is $1+|S|$. Distinct subsets give distinct
integers by unique factorization. The largest factor of each integer is
$p_0(a)$, so our chosen families for different weights are disjoint.
This does not say that a witness admits no other weights.

\begin{proof}[Proof of Corollary~\ref{density}]
Choose $\eta<\tau<1$ and apply the construction at every sufficiently
large $Y$. We have $(1-\delta)\mu>Y^\eta$ eventually and the right
side of \eqref{entropy} exceeds $(\log2)Y^\eta$. The exceptional set
has size $o(Y)$ by Lemma~\ref{supply}. This is the asserted natural
density. If we additionally require $(a,6)=1$, the count of qualifying
weights up to $Y$ is $Y/3+o(Y)$.
\end{proof}
\clearpage
\section{The common bound and the matching exponent}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Set $B=\log\log X$, $Y_0=(\tau\log X/B)^{1/\tau}$ and $Y=\fl{Y_0}$.
Since $\mu=Y^\tau$, monotonicity and $Y\sim Y_0$ give
\begin{align*}
 \mu\log Y &\le Y_0^\tau\log Y_0
  =\log X\left(1-\frac{\log B-\log\tau}{B}\right),\\
 \mu\log Y &\sim\log X .
\end{align*}
The construction gives
\[
  (1-\delta)\mu\log(2Y)\le\log n
     \le\log p_0+(1+\delta)\mu\log(3Y).
\]
Here $\log p_0=O_\theta(Y^\theta\log Y)=o(\mu)$, by the choice of
$Z$ in Lemma~\ref{crt}. The cost of the factor three and the upper tail
is $O(\mu)=O_\tau(\log X/B)$. Since $\log B-\log\tau$ tends to infinity,
this cost is absorbed by the available margin for all sufficiently large
$X$. Thus $n\le X$ and $\log n\sim\log X$, uniformly over the choices.
Equation \eqref{entropy} gives the claimed lower bound.

For the other direction, every positive integer with at least $k$
distinct prime divisors is divisible by a product of $k$ distinct primes.
Thus
\begin{align*}
 \#\{1\le n\le X:\omega(n)\ge k\}
 &\le\sum_{p_1<\cdots<p_k\le X}
        \left\lfloor\frac{X}{p_1\cdots p_k}\right\rfloor\\
 &\le\frac{X}{k!}\left(\sum_{p\le X}\frac1p\right)^k .
\end{align*}
The last step counts ordered tuples, allowing repetitions. The prime
reciprocal sum is $O(\log\log X)$ by partial summation and Chebyshev's
bound. Since $k\sim\tau\log X/\log\log X$, Stirling's formula yields
$\log(k!)=(\tau+o(1))\log X$ while $k\log(C\log\log X)=o(\log X)$ for fixed $C>0$.
This proves the upper bound without $\G$.
\end{proof}

\subsection*{What sharpness means}
For each nonexceptional weight the logarithm of the number of witnesses
with the stated factor-count restriction, divided by $\log X$, tends to
$1-\tau$ uniformly. This is not an asymptotic equivalent with a leading
constant. The upper bound does not apply to all witnesses after removing
the lower cutoff on $\omega(n)$. Nor do the two regimes combine freely:
$\omega(n)\ge a^\eta$ forces $2^{a^\eta}\le n$, already impossible below
$X$ for $a\asymp Y$ and $\tau<\eta$. The exceptional weights can include
any fixed finite set. In particular we do not deduce existence at weight
one.
\clearpage
\section{Formal scope and provenance}\label{scope}

The proof in the text assumes $\G$. The Lean 4.35.0 development
does not import a proof of $\G$. Nor does it yet derive the lower
bound from $\G$ alone. The following are the principal statements
in \code{Korselt.Almost}. The reference file \code{IntegerSpec.lean}
uses two separate files importing Mathlib only. Its statement
placeholders are not imported by the solution.

\begin{description}
\item[\code{sharp_upper}.] No analytic hypotheses. This is the upper
exponent for the rounded cutoff, for every positive tolerance.
\item[\code{count_from_fibres}, \code{density_from_fibres}.]
Assume $\G$ and a supply of at least $cY/(2\log(3Y))$ good primes
per shift outside a set of size $o(Y)$ for some fixed $c>0$.
These implications include auxiliary primes, the selection and
its numerical estimates, the exact window and natural density.
\item[\code{count_near}, \code{density_999}.]
Alternatively, with $\G$ the count needs only $Y^\alpha$ primes
for each fixed $\alpha<1$ in $(0,1)$, with the exceptional set
and threshold allowed to depend on $\alpha$. For the density
conclusion alone, $\theta=12/25$ and $\alpha=999/1000$ suffice.
\item[\code{cube_count}, \code{cube_density}.]
With $\G$ the two one-variable uniformity estimates above suffice.
The choice of positive $r\le1$ and the estimates themselves are inputs.
\item[\code{Window.integer_supply}.]
Lean verifies the lift from residues, normalization and centering.
The two consequences are \code{integer_count} and \code{integer_density}
in the same namespace. On the prime side it subtracts the two initial
sums before estimating the error. The supply implication does not
use $\G$; the count and density do. The analytic hypotheses are the
initial-interval $U^3$ estimate and the nonempty integer correlations
on $K$ from Section 2; neither is proved in the code. The same
$z=(6Y)^\theta$ and $r=\rho(1/\theta)$ serve for every nonempty
subsystem; the first estimate does not depend on either parameter.
\end{description}

Counts at integer $X$ have independent positive tolerances for the
exceptional fraction and exponent loss, with $\theta<\min(\tau,1/2)$
and exponent loss below $1-\tau$. The upper endpoint uses the floor,
the lower the ceiling, for the number of small factors.
For the density proof on the rounded scales, bad weights form
an intrinsic set. The unrounded scale tends to infinity and its
successive ratio tends to one, so rounding down changes it by a
relative $o(1)$. Thus $Y(X+1)\le 2^{1+1/\tau}Y(X)$ eventually.
The first scale reaching a given large $N$ therefore suffices by
monotonicity of the bad count. No density statement singles out $a=1$.

\subsection*{Authorship and method}
Daniele Cappello conceived and directed the UNICO/NOUS project.
AI systems from OpenAI and Anthropic contributed to the mathematical
arguments, their critical examination, the Lean developments and the
drafting of this text. This is a research preprint.
It has not undergone independent human peer review.


\begin{thebibliography}{99}
\raggedright
\bibitem{BEP} K. Bouall\`egue, O. Echi and R. G. E. Pinch,
\href{https://doi.org/10.1142/S1793042110002922}{\emph{Korselt numbers and sets}},
Int. J. Number Theory 6 (2010), 257--269.
\bibitem{Echi} O. Echi, \href{https://mathreports.ca/article/williams-numbers/}{\emph{Williams numbers}},
C. R. Math. Rep. Acad. Sci. Canada 29 (2007), 41--47.
\bibitem{Lachand} A. Lachand, \href{https://doi.org/10.4064/aa8153-9-2017}{\emph{On the representation of friable integers by linear forms}},
Acta Arith. 181 (2017), 97--110.
\bibitem{MV} H. L. Montgomery and R. C. Vaughan, \emph{Multiplicative Number Theory I: Classical Theory},
Cambridge University Press, \href{https://personal.science.psu.edu/rcv4/personal/Publications/MNTI/17.0_pp_419_451_Conditional_estimates.pdf\#page=7}{Chapter 13, Theorem 13.7}.
\bibitem{Sh} J. M. Shunia, \emph{Infinitely many Williams numbers},
\href{https://hexagonmath.org/2612.04961v2}{Hexagon 2612.04961v2}, 20 December 2026.
\bibitem{TT} T. Tao and J. Ter\"av\"ainen,
\href{https://doi.org/10.4171/JEMS/1404}{\emph{Quantitative bounds for Gowers uniformity of the M\"obius and von Mangoldt functions}},
J. Eur. Math. Soc. 27 (2025), 1321--1384.
\end{thebibliography}
\end{document}